\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Bounded error in Vojta's height inequality over complex function fields},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P^1}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Ram}{\operatorname{Ram}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\stag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\newcommand{\gb}[1]{2g(#1)-2}
\newcommand{\ind}{\mathbf 1}
\title{Bounded error in Vojta's height inequality\\ over complex function fields}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a smooth projective curve with reduced boundary over a complex function field, we bound the logarithmic canonical height by the geometric discriminant plus the truncated boundary count. On a fixed model the additive constant is uniform over all algebraic points outside the boundary, without a degree restriction. On the projective line, let~$x$ be a nonconstant meromorphic function on a compact Riemann surface~$C$ and let~$a_1,\ldots,a_n$ be distinct meromorphic functions different from~$x$, with~$n\ge3$. If~$E$ is the set of points where~$x$ meets at least one target, then
\begin{equation*}
 (n-2)\left(\deg x-\sum_{i=1}^n\deg a_i\right)\le 2g(C)-2+|E|\,.
\end{equation*} For every~$n$ and every total target degree, a single configuration attains equality for functions~$x$ of unbounded degree. The proof expresses the degree of the cotangent line at an extra marking in terms of pairwise intersections. For every~$g\ge2$ we also construct a family of curves of genus~$g$ over an elliptic curve for which the relative canonical height minus the discriminant has maximum~$4(g-1)^2$. Quadratic points of unbounded height attain this maximum.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Over a complex function field, Vojta's height inequality for curves holds with coefficient one and a bounded additive error. We use the ordinary geometric discriminant and count each place of contact with the boundary once. The error is uniform in the degree of the point. We determine the optimal constant for moving targets of prescribed total degree on the projective line and for a family of unmarked curves in every genus at least two.

\subsection{Moving targets}
Our base and covering curves are smooth, connected and projective over~$\CC$. We write~$g(C)=\dim_{\CC}H^1(C,\OO_C)$ and use~$\PP$ for the complex projective line. We regard a meromorphic function as a map~$u\colon C\to\PP$, allow the constant~$\infty$, and put~$\deg u=\deg u^*\OO_{\PP}(1)$. Thus every constant has degree zero.

Fix~$n\ge3$ and pairwise distinct maps~$a_1,\ldots,a_n\colon C\to\PP$. They may coincide at individual points. Let~$x\colon C\to\PP$ be nonconstant and different from each~$a_i$ as a map. Put
\begin{equation}\label{eq:data}
 d=\deg x,\qquad A=\sum_{i=1}^n\deg a_i,\qquad
 E_i=\{p\in C\mid x(p)=a_i(p)\},\qquad E=\bigcup_{i=1}^n E_i\,.
\end{equation}
The cardinality~$|E|$ counts each point once, even when several targets meet~$x$ there.

\begin{mainthm}[Moving targets]\label{thm:line}
For the maps in~\eqref{eq:data},
\begin{equation}\label{eq:line}
 (n-2)(d-A)\le\gb C+|E|\,.
\end{equation}
For every~$n\ge3$ and every integer~$A\ge0$, a single configuration of total degree~$A$ on~$\PP$ attains equality at arbitrarily large~$d$.
\end{mainthm}

For example, take the targets~$0,1,\infty,t$ and~$x=t^k$ on~$\PP_t$, with~$k\ge2$. Besides~$0,\infty$, the set~$E$ consists of the~$k$th and the~$(k-1)$st roots of unity. These two sets of roots have only~$1$ in common, so~$|E|=2k$ and both sides of~\eqref{eq:line} equal~$2(k-1)$. For constant targets, Riemann--Hurwitz gives~\eqref{eq:line} by counting the ramification over the targets. See also~\cite[Example~3.4]{LZZ} for three constant targets.

To compare height conventions, let~$\Gamma_u=\{(p,u(p))\mid p\in C\}$ be the graph of~$u$ on~$C\times\PP$ and let~$\operatorname{pr}_2$ be the second projection. The relative canonical bundle for the projection to~$C$ is~$\operatorname{pr}_2^*\OO_{\PP}(-2)$. The relative log canonical degree along~$\Gamma_x$ is
\begin{equation}\label{eq:product}
 H_{\rm prod}:=\deg_{\Gamma_x}\!\left(\operatorname{pr}_2^*\OO_{\PP}(-2)
 \otimes\OO\Bigl(\sum_{i=1}^n\Gamma_{a_i}\Bigr)\right)
 =-2d+\sum_{i=1}^n(d+\deg a_i)=(n-2)d+A\,.
\end{equation}
Indeed the diagonal in~$\PP\times\PP$ has bidegree~$(1,1)$. For fixed~$n,A$, the least uniform additive error over all configurations is therefore~$(n-2)A$ for~$(n-2)d$ and~$(n-1)A$ for~$H_{\rm prod}$.

Suppose~$a_i=u_i\circ\tau$ for a finite morphism~$\tau\colon C\to B$ of degree~$b$ and maps~$u_i\colon B\to\PP$. Yamanoi~\cite[Theorem~2, (1.1.4)]{Yamanoi} proves that for every~$\varepsilon>0$ there is a constant~$c_{n,\varepsilon}$ such that
\begin{equation*}
 (n-2-\varepsilon)d\le \sum_{i=1}^n |E_i|+2g(C)
 +c_{n,\varepsilon}b\bigl(\max_{1\le i\le n}\deg u_i+g(B)+1\bigr)\,.
\end{equation*}
A fixed projective change of coordinate makes all constant targets finite and preserves the degrees and contact sets. In the same setting, Theorem~\ref{thm:line} gives
\begin{equation*}
 (n-2)d\le\left|\bigcup_{i=1}^n E_i\right|+\gb C+(n-2)b\sum_{i=1}^n\deg u_i\,.
\end{equation*}
The two counts differ precisely when several targets meet~$x$ at the same place.

We prove Theorem~\ref{thm:line} in Sections~\ref{sec:psi} and~\ref{sec:count}. We mark~$x$ on the same rational curve as the targets and estimate the cotangent degree at this extra mark. The bound from~\cite[Proposition~2.3]{Xing} for a base of positive logarithmic canonical degree counts all collisions. We reproduce its proof. A cross-ratio calculation then measures the loss from counting the union. At a collision among the targets away from~$x$, the local intersection estimate saves the full cost of the extra puncture.

\subsection{Arbitrary curves over a function field}
Fix a base curve~$B$, write~$K=\CC(B)$, and fix an algebraic closure~$\overline K$. Let~$f\colon\mathcal X\to B$ be a surjective projective morphism from a normal integral projective surface. Assume that the generic fibre~$X$ is a smooth geometrically connected curve over~$K$. Let~$\mathcal D$ be a reduced effective Weil divisor on~$\mathcal X$, possibly zero, and let~$D$ be its restriction to~$X$. Write~$\supp\mathcal D$ for the union of its components. Fix a~$\QQ$-Cartier divisor~$L$ on~$\mathcal X$ with
\begin{equation}\label{eq:model}
 L|_X\sim_{\QQ}K_X+D\,.
\end{equation}
Here~$K_X$ is the divisor of a nonzero rational differential on~$X$. We write~$\sim$ for linear equivalence and~$\sim_{\QQ}$ for linear equivalence after multiplying both divisors by the same positive integer.

A morphism~$\nu\colon C\to\mathcal X$ is \emph{horizontal} if~$\tau=f\circ\nu$ is nonconstant. Put~$b=\deg\tau$. For an integer~$m>0$ such that~$mL$ is Cartier, set~$\deg\nu^*L=m^{-1}\deg\nu^*\OO_{\mathcal X}(mL)$. Passing to a common multiple shows independence of~$m$. This convention applies even when~$\nu(C)$ lies in the support of~$L$. For~$\nu(C)\not\subset\supp\mathcal D$ define
\begin{equation}\label{eq:heights}
 h_L(\nu)=\frac{\deg\nu^*L}{b},\qquad
 \Delta(\nu)=\frac{\gb C}{b},\qquad
 N^{(1)}_{\mathcal D}(\nu)=\frac{|\nu^{-1}(\supp\mathcal D)|}{b}\,.
\end{equation}
For an algebraic point~$P\in X(\overline K)\setminus\supp D$, take~$C$ to be the normalization of~$B$ in the residue field~$K(P)$. The generic map extends uniquely to~$\nu$ by properness~\cite[Tag 0BXZ]{Stacks}, and~$b=[K(P):K]$. Our geometric discriminant~$\Delta$ includes the base term~$\gb B$, as in~\cite[(1.5)]{LZZ}.

\begin{mainthm}[Bounded error in arbitrary degree]\label{thm:general}
For every fixed model~\eqref{eq:model} there is a constant~$c\ge0$ depending only on~$f,\mathcal D,L$ such that every horizontal map as in~\eqref{eq:heights} satisfies
\begin{equation}\label{eq:general}
 h_L(\nu)\le\Delta(\nu)+N^{(1)}_{\mathcal D}(\nu)+c\,.
\end{equation}
\end{mainthm}

Section~\ref{sec:reduction} deduces Theorem~\ref{thm:general} from Theorem~\ref{thm:line} by the finite projection argument of Yamanoi~\cite[pp.~290--292]{Yamanoi}. The extra branch values introduce additional marked points. We cancel their truncated count against the degree of an effective divisor on a fixed model.

\subsection{An exact constant without a boundary}
Replacing~$L$ by~$L+f^*H_0$ for a divisor~$H_0$ on~$B$ adds~$\deg H_0$ to the height. For an exact constant we must therefore specify the extension of the canonical bundle. On the nodal models used below we take the relative dualizing line bundle~$\omega_{\mathcal X/B}$. On the smooth locus of the surface it is~$\omega_{\mathcal X}\otimes f^*\omega_B^{-1}$, where~$\omega$ denotes the canonical bundle. Section~\ref{sec:canonical} describes its generator at a node.

\begin{mainthm}[Exact canonical error]\label{thm:exact}
For every integer~$g\ge2$ there is a normal double cover~$\mathcal X$ of a product of two elliptic curves such that projection to the first factor gives a family~$f\colon\mathcal X\to B$ of generic genus~$g$. On this fixed model, for~$\mathcal D=0$ and~$\OO_{\mathcal X}(L)\simeq\omega_{\mathcal X/B}$,
\begin{equation}\label{eq:maximum}
 \max_\nu\bigl(h_L(\nu)-\Delta(\nu)\bigr)=4(g-1)^2\,,
\end{equation}
where the maximum is over all horizontal maps of arbitrary degree. Algebraic points of degree two attain the maximum at arbitrarily large heights.
\end{mainthm}

We prove Theorem~\ref{thm:exact} in Section~\ref{sec:canonical}. The upper bound counts singular values of~$f$. Each such value contributes at most one, regardless of the number of nodes above it after base change and resolution. In the double cover, graphs through all crossings of the branch divisor realize the full contribution of every singular value.

\subsection{The dependence on the error parameter}
Write~$Q=\Delta+N^{(1)}_{\mathcal D}$. In a comparison with the arithmetic~$abc$ conjecture, Dimitrov~\cite[pp.~3--5]{Dimitrov} raised the possibility that an error of order~$1/\varepsilon$ accompanying~$(1+\varepsilon)Q$ might be essentially optimal over complex function fields. For the ordinary truncated count, the error can stay bounded as~$\varepsilon$ tends to zero. Indeed~$Q\ge-2$, so Theorem~\ref{thm:general} gives, for~$0<\varepsilon\le1$,
\begin{equation}\label{eq:epsilon}
 h_L-(1+\varepsilon)Q\le c-\varepsilon Q\le c+2\varepsilon\,.
\end{equation}
For the four targets above with the product height~\eqref{eq:product} and~$\tau$ the identity, we have~$h_L=2k+1$ and~$Q=2k-2$. Taking~$\varepsilon=k^{-2}$ makes the left side of~\eqref{eq:epsilon} tend to three. Thus a uniform error tending to zero need not suffice, even along points of growing height. Theorem~\ref{thm:exact} gives the same obstruction without a boundary.

Here and below, bounded terms are uniform in the point and its degree for fixed geometric data. For algebraic points, Yamanoi~\cite[Section~9, Theorem~5]{Yamanoi} obtains an error~$\varepsilon h_{\rm amp}+O_\varepsilon(1)$ for every~$\varepsilon>0$, where~$h_{\rm amp}$ is a height of an ample line bundle on~$X$, computed on a smooth projective model as in~\cite[Section~9.1]{Yamanoi}. His normalized ramification degree equals~$\Delta-(\gb B)$ by Riemann--Hurwitz. Omitting a fixed finite set of places changes the normalized truncated count by at most the size of that set.

Liu, Zhang and Zhang~\cite[(1.2)--(1.7), Theorem~1.3]{LZZ} use a finer count. Write~$\Omega^1_{C/\mathcal X}$ for the cokernel of~$\nu^*\Omega^1_{\mathcal X}\to\Omega^1_C$ and set
\begin{equation*}
 Q_{\rm corr}=Q-\frac1b\sum_{p\notin\nu^{-1}(\supp\mathcal D)}
 \operatorname{length}_{\OO_{C,p}}(\Omega^1_{C/\mathcal X})_p\,.
\end{equation*}
The sum is finite since~$\tau$ is generically unramified. They prove~$h_L\le(1+\varepsilon)Q_{\rm corr}+O(1/\varepsilon)$ for~$0<\varepsilon\le1$. Taking~$\varepsilon=(1+\max\{Q_{\rm corr},0\})^{-1/2}$ gives
\begin{equation*}
 h_L\le Q_{\rm corr}+O\bigl(\sqrt{1+\max\{Q_{\rm corr},0\}}\bigr)\,.
\end{equation*}
They obtain bounded error for pairs that become constant after a finite base change~\cite[Corollary~3.3]{LZZ}. Theorem~\ref{thm:general} gives bounded error for~$Q$ without a constancy assumption. The correction~$Q-Q_{\rm corr}$ can be unbounded even in degree two~\cite[Example~3.4]{LZZ}, so the corresponding assertion for~$Q_{\rm corr}$ remains a separate question.

\section{The cotangent line at the extra mark}\label{sec:psi}
The cotangent degree can be read from the poles of a normalized configuration. We first justify this calculation on the stable model, then bound the sum of the pole orders by the braid argument of~\cite[Section~2]{Xing}.

Let~$T\subset C$ be a nonempty finite set,~$U=C\setminus T$ and~$\delta=\gb C+|T|$. Take~$N\ge4$ ordered maps~$C\to\PP$ whose values are distinct on~$U$. A stable rational curve with~$N$ markings is a tree of projective lines with distinct labelled smooth points such that each component contains at least three special points, counting marks and branches of nodes.

We use the projective moduli space~$\overline{\mathcal M}_{0,N}$ of these curves and its universal family~\cite[Section~1.5, pp.~233--234]{Yamanoi}. The configuration gives a morphism from~$U$ to this space. Since~$C$ is smooth and the target is projective, the map extends uniquely over~$C$~\cite[Tag 0BXZ]{Stacks}. Pulling back the universal family gives~$\pi\colon\mathcal Y\to C$ with sections~$\sigma_1,\ldots,\sigma_N$. The cotangent line at mark~$i$ is
\begin{equation*}
 \mathcal L_i=\sigma_i^*\omega_{\mathcal Y/C},\qquad \deg\psi_i:=\deg_C\mathcal L_i\,.
\end{equation*}
Here~$\omega_{\mathcal Y/C}$ agrees with the sheaf of relative differentials near every mark. In particular, a local coordinate along a fibre at the mark gives a frame of~$\mathcal L_i$ by differentiation along the fibre.

\begin{prop}[Cotangent bound]\label{prop:xing}
If~$\delta\ge0$, then every mark~$i$ satisfies
\begin{equation}\label{eq:psi}
 \deg\psi_i\le\delta\,.
\end{equation}
\end{prop}

\begin{proof}
Choose a fibre coordinate~$z$ over~$U$ sending mark~$i$ to~$\infty$ and two other marks to~$0,1$. Label the finite coordinates~$z_1,\ldots,z_m$, where~$m=N-1$,~$z_1=0$ and~$z_2=1$. These are meromorphic functions on~$C$. For every~$p\in C$ put
\begin{equation*}
 u_p=\min_{2\le j\le m}\ord_p z_j\le0\,,
\end{equation*}
where~$\ord_p$ denotes order of vanishing, negative at a pole. We have~$u_p=0$ off~$T$.

Choose~$\ell$ attaining the minimum at~$p$. Over~$U$ the coordinate~$w=z/z_\ell$ assigns~$\infty,0,1$ to the chosen mark and the marks with coordinates~$0,z_\ell$. To extend this coordinate to a map on the stable family, retain these three labels, forget the others and stabilize~\cite[Section~1.5, pp.~237--238]{Yamanoi}. The resulting map to~$C\times\PP$ maps one component of each fibre isomorphically to~$\PP$ and contracts the remaining subtrees.

Every finite mark has finite image at~$p$, since~$z_j/z_\ell$ is regular there. The mark at infinity lies on the component mapped isomorphically. Indeed, a contracted subtree attached at one point must contain at least two marks. If it has~$v$ components and~$k$ marks, stability gives~$3v\le2(v-1)+1+k$. Contracting a subtree containing mark~$i$ would therefore send some other mark to infinity as well.

Consequently~$d_{\rm fib}(1/w)$ is a regular nonvanishing frame at~$\sigma_i(p)$, where~$d_{\rm fib}$ denotes relative differentiation. Over~$U$ it equals~$z_\ell\,d_{\rm fib}(1/z)$. Hence the rational section~$d_{\rm fib}(1/z)$ of~$\mathcal L_i$ has order~$-u_p$ at~$p$. We have proved, without a restriction on~$\delta$, that
\begin{equation}\label{eq:orders}
 \deg\psi_i=-\sum_{p\in T}u_p\,.
\end{equation}
If~$\delta=0$, then~$C$ is a sphere and~$|T|=2$. A nonconstant normalized coordinate would take the values~$0,1,\infty$ at three distinct points of~$T$. All coordinates are therefore constant and~\eqref{eq:orders} gives degree zero. Assume henceforth that~$\delta>0$.

\emph{Local monodromy.}
Write~$B_m$ for the fundamental group of the space of unordered configurations of~$m$ distinct points of~$\CC$. Fix a base point of~$U$ and use its configuration as base point in this space. The paths of the finite marks along loops define a homomorphism~$\rho\colon\pi_1(U)\to B_m$. We multiply loops and braids in the order of traversal. Let~$Z$ be the full positive twist, one counterclockwise rotation of all strands. For~$m\ge3$ the fractional Dehn twist coefficient~$c_m\colon B_m\to\mathbb R$ satisfies, for braids~$\alpha,\beta$ and~$j\in\ZZ$,
\begin{align*}
 c_m(\alpha^j)&=j c_m(\alpha),&
 \abs{c_m(\alpha\beta)-c_m(\alpha)-c_m(\beta)}&\le1,\\
 c_m(Z)&=1,& c_m|_{B_{m-1}}&=0\,.
\end{align*}
Here~$B_{m-1}$ is the standard subgroup supported in a disk containing~$m-1$ strands and excluding the remaining strand~\cite[Theorem~1 and preceding paragraph, p.~274]{Feller}. A function with the first two properties is called a homogeneous quasimorphism of defect at most one. For any such function~$c$, the defect bound gives~$|c(\beta\alpha^j\beta^{-1})-c(\alpha^j)|\le2$. Divide by~$j$ and let~$j\to\infty$ to obtain conjugacy invariance. If~$\alpha,\beta$ commute, the same argument applied to~$(\alpha\beta)^j=\alpha^j\beta^j$ gives~$c(\alpha\beta)=c(\alpha)+c(\beta)$.

On a small positive loop~$\gamma_p$ around~$p$, the original configuration is the rescaled one multiplied by~$z_\ell$. Scalar multiplication defines a map from the product of~$\CC^*$ with configuration space. The images of the two fundamental groups commute. The scalar has winding number~$u_p$ by the argument principle and therefore contributes~$Z^{u_p}$. The rescaled strands move in disjoint small disks about their limits. At least two disks are occupied. Each disk motion is supported on a proper subset of the strands. Transporting the disk to a standard subdisk conjugates this motion into~$B_{m-1}$. The disk motions commute because their supports are disjoint. Their total coefficient is zero, giving~$c_m(\rho(\gamma_p))=u_p$ as in~\cite[Lemma~2.1]{Xing}.

\emph{Summing over the base.}
Remove small open disks at~$T$ and cut the surface into pairs of pants, that is, spheres with three boundary circles. There are~$\gb C+|T|$ pieces by Euler characteristic. Reverse the induced boundary orientations on each piece so that puncture loops are positive. With suitable paths to a basepoint and ordering, the three boundary braids~$\alpha,\beta,\gamma$ have product one. For a piece~$P$ put
\begin{equation*}
 h_i(P)=1+c_m(\alpha)+c_m(\beta)+c_m(\gamma)
       =1+c_m(\alpha)+c_m(\beta)-c_m(\alpha\beta)\,.
\end{equation*}
The defect bound gives~$0\le h_i(P)\le2$, with~$h_i(P)=1$ if the braids commute. Contributions from each internal circle cancel by conjugacy invariance and inversion. Summing over the pieces and using~\eqref{eq:orders} now gives
\begin{equation*}
 \sum_P h_i(P)=\delta+\sum_{p\in T}u_p=\delta-\deg\psi_i\ge0\,.\qedhere
\end{equation*}
\end{proof}

\section{Contact orders and equality}\label{sec:count}
We now apply~\eqref{eq:orders} to the~$n+1$ marks in~\eqref{eq:data}, with~$x$ at infinity. For distinct maps~$v,w\colon C\to\PP$ define~$I_p(v,w)$ to be zero if their values differ at~$p$. At a common value, choose a local coordinate~$y$ on~$\PP$ there and set
\begin{equation*}
 I_p(v,w)=\ord_p(y\circ v-y\circ w)\,.
\end{equation*}
A coordinate change multiplies the difference by a unit. Thus this is the local intersection number of the graphs, including at infinity. The diagonal calculation in~\eqref{eq:product} gives~$\sum_{p\in C}I_p(v,w)=\deg v+\deg w$. For~$1\le i,j\le n$ with~$i\ne j$, put
\begin{equation*}
 m_{ip}=I_p(x,a_i),\qquad I_{ij,p}=I_p(a_i,a_j),\qquad
 M_p^*=\max_{1\le i<j\le n}\{m_{ip}+m_{jp}-I_{ij,p}\}\,.
\end{equation*}
Let~$S=\{p\in C\mid I_{ij,p}>0\text{ for some }i<j\}$ and~$T=S\cup E$. These sets are finite and~$E$ is nonempty since~$\sum_p m_{ip}=d+\deg a_i>0$ for each~$i$.

\begin{lem}[The cross-ratio formula]\label{lem:blow}
For the marks~$a_1,\ldots,a_n,x$ we have
\begin{equation}\label{eq:max}
 \deg\psi_x=\sum_{p\in C}M_p^*-2d\,.
\end{equation}
\end{lem}

\begin{proof}
Near~$p$ represent each map by a pair of holomorphic homogeneous coordinates with no common zero. Write~$[v,w]$ for the determinant of the two columns representing~$v,w$. Its order is~$I_p(v,w)$ by passing to an affine coordinate containing both values. The coordinate taking~$x,a_1,a_2$ to~$\infty,0,1$ assigns to the targets the functions
\begin{equation*}
 z_i=\frac{[a_i,a_1][a_2,x]}{[a_i,x][a_2,a_1]}\qquad(1\le i\le n).
\end{equation*}
The choices of homogeneous coordinates cancel in each quotient. Subtracting and factoring the determinant gives
\begin{equation*}
 z_i-z_j=\frac{[a_i,a_j][a_1,x][a_2,x]}
 {[a_i,x][a_j,x][a_2,a_1]}\qquad(i<j).
\end{equation*}
Since~$z_1=0$, the minimum~$u_p$ of the orders of the nonzero coordinates equals the minimum of the orders of all pairwise differences. Indeed every difference has order at least~$u_p$, and subtracting zero realizes the minimum. Hence
\begin{equation*}
 u_p=m_{1p}+m_{2p}-I_{12,p}-M_p^*\,.
\end{equation*}
Off~$T$ both sides vanish. Summing the first three terms over~$C$ gives~$(d+\deg a_1)+(d+\deg a_2)-(\deg a_1+\deg a_2)=2d$. Formula~\eqref{eq:orders} now gives~\eqref{eq:max}.
\end{proof}

Let~$\ind_V(p)$ be one for~$p\in V$ and zero otherwise. Subtract one at each puncture caused solely by a collision of targets. The resulting local remainder is
\begin{equation}\label{eq:slack}
 \lambda_p=\sum_{1\le i<j\le n}I_p(a_i,a_j)
       -\sum_{i=1}^n m_{ip}+M_p^*-\ind_{S\setminus E}(p)\,.
\end{equation}

\begin{prop}\label{prop:defect}
The numbers~$\lambda_p$ in~\eqref{eq:slack} are nonnegative and satisfy
\begin{equation}\label{eq:defect}
 \gb C+|E|-(n-2)(d-A)
 =\bigl(\gb C+|T|-\deg\psi_x\bigr)+\sum_{p\in C}\lambda_p\,.
\end{equation}
\end{prop}

\begin{proof}
Fix~$p\in E$ and choose~$j$ maximizing~$m_{jp}$. For~$i\ne j$ the order of a difference gives~$I_{ij,p}\ge\min\{m_{ip},m_{jp}\}=m_{ip}$. This uses a common coordinate at~$x(p)$ for positive orders and nonnegativity otherwise. For any~$k\ne j$, the inequality~$M_p^*\ge m_{jp}+m_{kp}-I_{jk,p}$ cancels the contribution of the pair~$\{j,k\}$. With all indices ranging from~$1$ to~$n$, this gives
\begin{equation*}
 \lambda_p\ge\sum_{i\ne j,k}(I_{ij,p}-m_{ip})
    +\sum_{\substack{u<v\\u,v\ne j}}I_{uv,p}\ge0\,.
\end{equation*}
If~$p\notin E$, every~$m_{ip}$ vanishes. The pair sum plus~$M_p^*$ is the sum of all pair orders with one smallest order removed. At~$p\in S$ this leaves at least one positive order, since~$n\ge3$. At~$p\notin S$ the remainder is zero.

Each target degree occurs~$n-1$ times in the total pair sum, while the sum of all~$m_{ip}$ is~$nd+A$. By Lemma~\ref{lem:blow},
\begin{equation*}
 \sum_{p\in C}\lambda_p=(n-1)A-(nd+A)+\deg\psi_x+2d-|S\setminus E|\,.
\end{equation*}
Using~$|T|=|E|+|S\setminus E|$ yields~\eqref{eq:defect}.
\end{proof}

\paragraph{A collision away from the point.}
Take~$a_1=t$,~$a_2=2t$,~$a_3=3t$ and~$x=t+2$ on~$\PP_t$. At~$t=0$ the three pair orders equal one and all the contact orders with~$x$ vanish. Thus~$M_0^*=-1$ and~$\lambda_0=3-1-1=1$. The negative sign records that the component carrying~$x$ alone becomes unstable when the three targets coalesce.

\begin{proof}[Proof of Theorem~\ref{thm:line}]
If~$\gb C+|T|\ge0$, apply Proposition~\ref{prop:xing} to the~$n+1$ marks on~$C\setminus T$. By~\eqref{eq:psi} and Proposition~\ref{prop:defect}, both terms on the right of~\eqref{eq:defect} are nonnegative. This includes the twice-punctured sphere.

Since~$E\ne\varnothing$, the only remaining case is~$C=\PP$ and~$T=E=\{p\}$. Put~$d_i=\deg a_i$. All contacts with~$x$ occur at~$p$, so every pair satisfies
\begin{equation*}
 d_i+d_j\ge I_{ij,p}\ge\min\{d+d_i,d+d_j\}=d+\min\{d_i,d_j\}\,.
\end{equation*}
At most one~$d_i$ can be less than~$d$. Thus~$A\ge(n-1)d$ and~$(n-2)(d-A)\le-1=\gb C+|E|$.

For sharpness, let~$\mu_j=\{z\in\CC^*\mid z^j=1\}$ for~$j\ge1$. If~$A=0$, take constant targets including~$0,\infty$ and~$x=t^k$ on~$\PP_t$. Then~$|E|=2+(n-2)k$ for all~$k\ge1$. If~$A>0$ and~$n=3$, choose~$0,\infty,t^A$ and~$x=t^{A+k}$. The set~$E=\{0,\infty\}\cup\mu_k$ gives equality for every~$k\ge1$.

For~$A>0$ and~$n\ge4$, write~$r=n-3$. On~$\PP_t$ take the constant targets~$\{0,\infty\}\cup\mu_r$ and the single moving target~$t^A$. Choose any~$k\ge2$ with~$k\equiv1\pmod r$ and put~$x=t^{Ak}$. The contact set is
\begin{equation*}
 E=\{0,\infty\}\cup\mu_{Akr}\cup\mu_{A(k-1)}\,.
\end{equation*}
The last two sets meet in~$\mu_{Ar}$ because~$\gcd(kr,k-1)=r$. Consequently
\begin{equation*}
 |E|-2=Akr+A(k-1)-Ar=(n-2)(Ak-A)\,,
\end{equation*}
as required for arbitrarily large~$k$.
\end{proof}

\section{Descent and finite maps}\label{sec:reduction}
We use a fixed cover of~$B$ to split the targets of a finite projection. Keeping the branch values of the cover among the punctures makes the logarithmic degree scale exactly.

For a finite morphism~$\eta\colon V\to W$ of smooth projective curves in characteristic zero, let~$e_z(\eta)$ be the local degree at~$z$. Write~$\Ram(\eta)$ for its ramification divisor, whose multiplicity at a geometric point~$z$ is~$e_z(\eta)-1$. We use Riemann--Hurwitz in the form~$K_V\sim\eta^*K_W+\Ram(\eta)$~\cite[Tag 0C1B]{Stacks}.

\begin{lem}[A fixed splitting cover]\label{lem:split}
Let~$j\colon B'\to B$ be a finite morphism of degree~$r_0$ with branch locus~$J_0\subset B$. Given~$\tau\colon C\to B$ of degree~$b>0$, let~$C'$ be the normalization of any irreducible component of~$C\times_B B'$ dominating~$C$, taken with its reduced structure. Write~$\alpha\colon C'\to C$ and~$\beta\colon C'\to B'$ for the projections and set~$\ell=\deg\alpha$,~$m'=\deg\beta$. For any finite~$V_0\subset C$,
\begin{equation}\label{eq:split}
 \frac{\gb{C'}+|\alpha^{-1}V_0|}{\ell}
 =\gb C+|V_0|+
 \frac1\ell\sum_{p'\notin\alpha^{-1}V_0}\bigl(e_{p'}(\alpha)-1\bigr)\,.
\end{equation}
The last term is at most~$b|J_0|$ and vanishes if~$\tau^{-1}J_0\subset V_0$. Moreover~$\ell b=m'r_0$.
\end{lem}

\begin{proof}
Over~$p\in V_0$ the ramification degree of~$\alpha$ is~$\ell-|\alpha^{-1}(p)|$. Subtracting these contributions in Riemann--Hurwitz gives~\eqref{eq:split}. Away from~$\tau^{-1}J_0$ the fibre product is finite \'etale over~$C$, so normalization does not change it there. Thus the remaining ramification lies over at most~$b|J_0|$ points of~$C$ and contributes at most~$\ell$ per point before division. Finally~$\tau\circ\alpha=j\circ\beta$ gives the degree relation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
As in~\cite[Section~9.2]{Yamanoi}, choose a nonconstant rational function on~$X$. It induces a finite separable map~$F\colon X\to\PP_K$ since~$X$ is a smooth projective curve and~$K$ has characteristic zero. On the target take the reduced divisor~$T_0$ supported on the union of~$0,1,\infty$, the branch values of~$F$ and the images of~$D$. The three constant values ensure~$n_0:=\deg T_0\ge3$. Set
\begin{equation*}
 D^+=(F^*T_0)_{\red},\qquad R=D^+-D\ge0\,,
\end{equation*}
where reduction replaces every positive multiplicity by one. At each point over~$T_0$ the difference between the full and reduced multiplicities is the local degree minus one. This accounts for all ramification. Consequently
\begin{equation}\label{eq:logRH}
 K_X+D+R\sim F^*(K_{\PP_K}+T_0)\sim (n_0-2)F^*[\infty]\,.
\end{equation}
Here~$[\infty]$ denotes the degree-one divisor at infinity, and the last equivalence uses~$\operatorname{Pic}(\PP_K)\simeq\ZZ$ via the degree.

\emph{Comparing divisors on the model.}
Take~$\mathcal Y_0$ to be the normalization of the closure of the graph of~$F$ in~$\mathcal X\times\PP$. Write~$q\colon\mathcal Y_0\to\mathcal X$ and~$G\colon\mathcal Y_0\to\PP$ for the projections, and~$f_0=f\circ q$. Over the generic fibre~$q$ is an isomorphism. The generic lift of~$\nu$ therefore extends by properness to a map~$\widetilde\nu\colon C\to\mathcal Y_0$ with~$q\circ\widetilde\nu=\nu$. Define~$y=G\circ\widetilde\nu$.

By~\eqref{eq:logRH} the~$\QQ$-Cartier divisor~$M=(n_0-2)G^*[\infty]-q^*L$ restricts to a divisor~$\QQ$-linearly equivalent to~$R$. Choose~$u>0$ so that~$uM$ is Cartier and~$(uM)|_X\sim uR$. Such an integer exists by the definition of~$\QQ$-linear equivalence and passage to a common multiple. A section on~$X$ with divisor~$uR$ defines a rational section of~$\OO_{\mathcal Y_0}(uM)$, since the generic fibre and~$\mathcal Y_0$ have the same function field. Its poles are vertical, that is, supported in fibres. Adding~$f_0^*H_0$ for a sufficiently large effective divisor~$H_0$ on~$B$ makes its divisor effective, since each vertical prime in the pole divisor occurs with positive coefficient in its fibre. On each trivializing affine open, the normal coordinate ring is the intersection of its localizations at height-one primes~\cite[Tag 0AVB]{Stacks}. Thus removing the divisorial poles suffices for regularity. We obtain an effective Cartier divisor
\begin{equation}\label{eq:effective}
 Z_0\sim uM+f_0^*H_0,\qquad Z_0|_X=uR\,.
\end{equation}
Write~$\overline R$ for the reduced closure of~$R$ on~$\mathcal Y_0$. Away from finitely many values of~$B$, the surface is smooth over the base,~$\overline R$ is finite \'etale over the base and~$Z_0=u\overline R$. Indeed the horizontal components are generically separable, and the vertical part of~$Z_0$ has finite image.

\emph{Splitting the targets.}
Normalize~$B$ in a fixed finite splitting field for~$T_0$ to obtain~$j\colon B'\to B$ as in Lemma~\ref{lem:split}. The points of~$T_0$ over that field extend to distinct maps~$a'_i\colon B'\to\PP$ for~$1\le i\le n_0$. Put~$A'=\sum_{i=1}^{n_0}\deg a'_i$. On~$\mathcal Y'=\mathcal Y_0\times_B B'$ write~$q'$ and~$f'$ for the projections to~$\mathcal Y_0$ and~$B'$, and put~$G'=(f',G\circ q')\colon\mathcal Y'\to B'\times\PP$.

Choose a finite set~$J\subset B$ containing~$J_0$ and the exceptional values above. Enlarge~$J$ so that over~$B'\setminus j^{-1}J$ the target graphs are disjoint and the following sets coincide.
\begin{equation*}
 (G')^{-1}\Bigl(\bigcup_{i=1}^{n_0}\Gamma_{a'_i}\Bigr)
 =(q')^{-1}\bigl(q^{-1}(\supp\mathcal D)\cup\overline R\bigr)\,.
\end{equation*}
Indeed, the two closed sets have the same generic fibre by the definition of~$D^+$. Their horizontal components are the closures of those generic components. The remaining components, and the pairwise intersections of the target graphs, lie over only finitely many base points. All these choices are independent of~$\nu$.

\emph{Removing the extra marks.}
First suppose the generic point of~$\widetilde\nu$ avoids~$R$. Put
\begin{equation*}
 V_D=\nu^{-1}(\supp\mathcal D),\qquad
 V_R=\widetilde\nu^{-1}(\overline R)\setminus\tau^{-1}J,\qquad
 V_0=V_D\cup V_R\cup\tau^{-1}J\,.
\end{equation*}
The divisor~$\widetilde\nu^*Z_0$ is effective. Its multiplicity at every point of~$V_R$ is at least~$u$, since locally~$Z_0$ is cut out by the~$u$th power of an equation for~$\overline R$. Taking degrees in~\eqref{eq:effective} and dividing by~$u$ gives
\begin{equation}\label{eq:remove}
 \deg\nu^*L+|V_R|\le(n_0-2)\deg y+b\,\frac{\deg H_0}{u}\,.
\end{equation}

If~$y$ is nonconstant, apply Theorem~\ref{thm:line} on~$C'$ to~$y\circ\alpha$ and the targets~$a'_i\circ\beta$. The targets remain distinct since~$\beta$ is surjective. The generic point avoids~$D^+$, so none of these targets agrees identically with~$y\circ\alpha$. The support equality above puts every contact in~$\alpha^{-1}V_0$. Since~$\tau^{-1}J_0\subset V_0$, Lemma~\ref{lem:split} gives
\begin{equation*}
 (n_0-2)(\ell\deg y-m'A')\le\gb{C'}+|\alpha^{-1}V_0|
 =\ell\bigl(\gb C+|V_0|\bigr)\,.
\end{equation*}
Divide by~$\ell b=m'r_0$ and use~$|V_0|\le |V_D|+|V_R|+b|J|$ to obtain
\begin{equation*}
 (n_0-2)\frac{\deg y}{b}\le
 \frac{\gb C+|V_D|+|V_R|}{b}
 +|J|+\frac{(n_0-2)A'}{r_0}\,.
\end{equation*}
Substituting in~\eqref{eq:remove} cancels~$|V_R|/b$ after normalization. This proves~\eqref{eq:general} in the present case with
\begin{equation}\label{eq:constant}
 c_0=|J|+\frac{(n_0-2)A'}{r_0}+\frac{\deg H_0}{u}\,.
\end{equation}

\emph{Exceptional images.}
When~$y$ is constant and the point avoids~$R$, inequality~\eqref{eq:remove} gives~$h_L\le\deg H_0/u$. If the generic point lies in~$R$, the lifted curve maps onto one of finitely many horizontal components of~$\overline R$. The map factors through its normalization since~$C$ is normal. On the normalization of each component the ratio of the degree of~$q^*L$ to the degree over~$B$ is fixed. Any further cover multiplies both degrees by the same integer. Thus~$h_L$ is bounded above in both cases, and~$\Delta\ge-2$ while the count is nonnegative. A fixed increase of~$c_0$ in~\eqref{eq:constant} suffices for all the remaining maps.
\end{proof}

\section{The exact error on a family of double covers}\label{sec:canonical}
We first bound the degree of the relative dualizing line bundle on a horizontal curve in terms of the singular values. The count in this bound is unchanged when resolving a node introduces many more nodes over the same value. We then construct a family on which every singular value contributes the full amount.

\subsection{Sections of nodal families}
Let~$\pi\colon Y\to C$ be a surjective morphism from a smooth projective surface with connected reduced fibres and smooth general fibre of genus~$g\ge2$. Assume that the singularities in the fibres are nodes, locally given by~$uv=r$ for a base parameter~$r$. Put~$H=g(C)$ and~$T=\{p\in C\mid\pi^{-1}(p)\text{ is singular}\}$. Assume that each rational component of a normalized fibre contains at least two points over nodes. In counting these points a self-node contributes two.

\begin{prop}[Section bound]\label{prop:section}
If~$2H-2+|T|\ge0$, then every section~$\sigma\colon C\to Y$ satisfies
\begin{equation}\label{eq:section}
 \bigl|\deg\sigma^*\omega_{Y/C}\bigr|=|\sigma^2|\le 2H-2+|T|\,,
\end{equation}
where~$\sigma^2$ denotes the self-intersection of its image.
\end{prop}

\begin{proof}
The section misses the nodes, since the differential of~$\pi$ vanishes at a node and~$\pi\circ\sigma$ is the identity. Its normal line is therefore the vertical tangent line. Dualizing gives~$\deg\sigma^*\omega_{Y/C}=-\sigma^2$.

\emph{Monodromy with a boundary circle.}
Remove an open disk about the section point in a smooth fibre to obtain a compact oriented surface~$\Sigma$ with one boundary circle~$\partial$. Write~$G_\partial$ for the group of orientation-preserving diffeomorphisms of~$\Sigma$ up to isotopy, fixing~$\partial$ pointwise throughout. We use composition as the group law, with the rightmost map acting first. A positive Dehn twist is a right-handed full twist in an annulus about a simple closed curve. Denote by~$t_\partial$ the twist parallel to~$\partial$. It is central because every element preserves the isotopy class of that curve. In genus~$g\ge2$ it generates the infinite cyclic kernel of capping the boundary by a disk with a marked centre~\cite[Section~2.1]{BKM}.

Fix a base point in~$C\setminus T$ and disjoint small disks about the points of~$T$. Choose paths from the base point to their boundaries. For~$p\in T$, let~$M_p$ denote the monodromy around the corresponding positive loop, lifted to~$G_\partial$ by a parametrization of the section disk extending over the base disk.

Take disjoint coordinate neighbourhoods~$uv=r$ of the nodes over~$p$, away from the section. Each cuts out an annulus on a nearby smooth fibre. Its core circle, called the vanishing cycle, shrinks to the node. As~$r$ traverses a positive loop, the relation~$v=r/u$ gives one full twist between the ends of the annulus. The complement forms a smooth bundle over the whole disk. To trivialize it, lift radial paths using a horizontal distribution that agrees with the product coordinates on the boundary collars and on the section disk. It follows that~$M_p$ is the product of positive twists in the disjoint annuli. In particular, the factors within~$M_p$ commute.

Every vanishing cycle is essential in the closed fibre obtained by filling~$\partial$. Otherwise an innermost disk bounded by one of these circles would contain no other vanishing circle. Cutting along all the circles and capping the new boundaries gives the normalization of the nodal fibre. The disk would give a rational component with only one point over a node, contrary to hypothesis.

\emph{The section relation.}
To apply the monodromy relation of Baykur, Korkmaz and Monden~\cite[Section~2.1, pp.~6001--6003]{BKM}, separate the critical values inside each base disk. In each node chart translate~$uv$ by a different small constant multiplied by a smooth cutoff equal to one near the node and zero near the edge of the chart. Submersivity persists on the compact transition regions for sufficiently small translations. The resulting Lefschetz fibration is relatively minimal since none of the vanishing cycles bounds a disk. Neither the section nor the outer monodromy has changed. The twists in a given base disk, transported along a common path to that disk, still have product~$M_p$.

Choose the order of the disk paths and the handle loops in the base relation as in~\cite[Section~2.1]{BKM}. Write~$\alpha_j,\beta_j\in G_\partial$ for the lifted monodromies of the~$j$th pair of handle loops, using a parametrized section disk. With~$[a,b]=aba^{-1}b^{-1}$, the lifted relation is
\begin{equation}\label{eq:boundary}
 t_\partial^{-\sigma^2}
 =\prod_{p\in T}M_p\,\prod_{j=1}^{H}[\alpha_j,\beta_j]\quad\text{in }G_\partial\,.
\end{equation}
The Euler number of the normal bundle is~$\sigma^2$. The boundary exponent in this convention is its negative~\cite[p.~6003]{BKM}. Changing a lift of a handle monodromy by a power of the central twist does not affect its commutator.

\emph{The contribution of a singular value.}
By Feller, Hubbard and Turner~\cite[Proposition~12 and Corollary~14]{FHT}, the group~$G_\partial$ has a homogeneous quasimorphism~$c_\partial$ of defect at most one, with~$c_\partial(t_\partial)=1$. Its value on any element fixing an essential arc class from a fixed point of~$\partial$ back to~$\partial$ is zero. Here the endpoints are fixed and essential means not homotopic into the boundary. Indeed a positive value forces every such arc strictly to the right, and a negative value does the same for the inverse.

For each vanishing circle, cut~$\Sigma$ along that circle alone. The component incident to~$\partial$ has positive genus. For a nonseparating circle its genus is~$g-1$, and in the separating case a genus-zero side after filling~$\partial$ would be a disk. An arc from~$\partial$ around a handle in this component and back to~$\partial$ is essential and can avoid the twist annulus. Thus each twist has coefficient zero. By additivity on commuting elements, proved in Section~\ref{sec:psi}, we have~$c_\partial(M_p)=0$. The arc may be chosen separately for each twist.

\emph{Counting the defects.}
Each commutator has absolute coefficient at most one, since~$aba^{-1}$ and~$b^{-1}$ have opposite coefficients. Count the right side of~\eqref{eq:boundary} as~$N=H+|T|$ factors. For~$N\ge2$ the product of the first~$N-1$ commutes with the last factor because their product is central. The final multiplication therefore costs no defect. This gives
\begin{equation*}
 |\sigma^2|\le\sum_{j=1}^H |c_\partial([\alpha_j,\beta_j])|+N-2
 \le H+N-2=2H-2+|T|\,.
\end{equation*}
The only remaining case allowed by the hypothesis is~$H=1$ and~$T=\varnothing$. If~$[a,b]$ is central, then~$[a^m,b]=[a,b]^m$ for every~$m\ge1$ by induction. The commutator bound and homogeneity force~$c_\partial([a,b])=0$, as required.
\end{proof}

\subsection{Horizontal maps and base change}
We pass from sections to horizontal maps. A ramified cover of the base can introduce singularities in the total space even when the original surface is smooth. The following calculation keeps track of the relative dualizing bundle through the resolution.

\begin{prop}[Height on a nodal model]\label{prop:nodal}
Let~$f\colon\mathcal X\to B$ be as in Section~\ref{sec:intro} with~$\mathcal D=0$. Suppose the generic genus is~$g\ge2$ and the fibres are connected, reduced and at worst nodal. At each node assume the local analytic equation is~$xy=t^m$ with~$t$ a base parameter and~$m\ge1$. Suppose that every rational component of a normalized fibre has at least two points over nodes. Let~$S$ now denote the set of singular values of~$f$ and assume~$\gb B+|S|\ge0$. For~$L$ a divisor of the relative dualizing bundle~$\omega_{\mathcal X/B}$ and every horizontal map~$\nu$,
\begin{equation}\label{eq:nodal}
 h_L(\nu)-\Delta(\nu)\le\frac{|\tau^{-1}S|}{b}\le |S|\,.
\end{equation}
\end{prop}

\begin{proof}
The morphism~$f$ is flat, since its local rings over the closed points of~$B$ are torsion free over the corresponding discrete valuation rings~\cite[Tag 0539]{Stacks}. Set~$T=\tau^{-1}S$. By Riemann--Hurwitz, the contribution of ramification over~$S$ is~$b|S|-|T|$, so~$\gb C+|T|\ge b(\gb B+|S|)\ge0$.

At~$p\in T$ with~$e=e_p(\tau)$, choose a parameter~$r$ with~$t=r^e$. The surface~$\mathcal X\times_B C$ has equation~$xy=r^q$ near the base-changed node, with~$q=me$. The only possible singularities are isolated. The local ring at such a point is normal, as it is the invariant ring for~$(u,v)\mapsto(\zeta u,\zeta^{-1}v)$,~$\zeta^q=1$, with invariants~$x=u^q$,~$y=v^q$,~$r=uv$. The relative dualizing line pulls back under the base change. On the smooth locus this follows from base change for differentials. At a node the residue of~$dx\wedge dy/(xy-t^m)$ along the hypersurface gives, up to sign, the relative generator~$dx/x=-dy/y$. The same generator works after substitution. These expressions agree as relative rational differentials and give a frame of the dualizing line even at the node.

For~$q>1$ the singularity is of type~$A_{q-1}$. We recall the resolution to check its effect on the height~\cite[Example~55.14.1]{Stacks}. Blow up the origin. In the~$x$-chart write~$r=xv$ and~$y=x^{q-1}v^q$. This chart is smooth with base map~$r=xv$, and~$dx/x$ is a generator of its relative dualizing line. The~$y$-chart is symmetric. In the~$r$-chart, putting~$x=rx'$ and~$y=ry'$ gives
\begin{equation*}
 x'y'=r^{q-2},\qquad \frac{dx}{x}=\frac{dx'}{x'}\quad\text{relative to }r\,.
\end{equation*}
For~$q=2$ this middle chart is smooth over the base, and for~$q=3$ its total space is smooth. For larger~$q$ repeat at the remaining singular point. The resolution inserts a chain of~$q-1$ rational curves between the branches. Indeed the first blowup gives one conic for~$q=2$ and two lines meeting in the middle chart for~$q>2$, where the exponent drops by two. Each inserted component has two points over nodes. The old components retain their branch counts, including at self-nodes, and the singular values remain exactly~$T$. The generator calculation shows that the resolution is crepant, with no correction to the relative dualizing line.

Write~$\pi\colon Y\to C$ for the resolved family and~$\eta\colon Y\to\mathcal X$ for the natural map. The graph of~$\nu$ gives a section on the fibre product. Its generic lift extends to a section~$\sigma$ of~$\pi$ by properness, even when~$\nu$ passes through a node. Since~$\eta\circ\sigma=\nu$ and~$\omega_{Y/C}\simeq\eta^*\omega_{\mathcal X/B}$, we have
\begin{equation*}
 b\,h_L(\nu)=\deg\sigma^*\omega_{Y/C}=-\sigma^2\le\gb C+|T|
\end{equation*}
by~\eqref{eq:section} in Proposition~\ref{prop:section}. Divide by~$b$ and use~$|T|\le b|S|$ to obtain~\eqref{eq:nodal}.
\end{proof}

For comparison, Tan~\cite[Theorem~A, p.~124]{Tan} gives an explicit bound for algebraic points on a nontrivial relatively minimal semistable fibration with smooth total space. With~$L=K_{\mathcal X/B}$ the relative canonical divisor and~$L^2$ its self-intersection, his estimate reads
\begin{equation*}
 h_L\le(2g-1)(\Delta+|S|)-L^2\,.
\end{equation*}
Under the hypotheses of Proposition~\ref{prop:nodal} the coefficient of~$\Delta$ in~\eqref{eq:nodal} is one. The next construction shows that even with this coefficient the term~$|S|$ can be attained.

\subsection{Double covers of a product of elliptic curves}
\begin{proof}[Proof of Theorem~\ref{thm:exact}]
The branch divisor will have~$4(g-1)^2$ crossings over distinct base points. We construct graphs passing through all of them transversely to both branches. Each crossing contributes two to the intersection number and no ramification to the induced double cover.

Fix~$g\ge2$ and put~$s=g-1$. Let~$P=\CC/\Lambda$ be a complex elliptic curve, where~$\Lambda$ is a lattice of rank two. We use additive notation, with multiplication~$[j]z=jz$ and kernel~$P[j]$. For~$j\ge1$ this is an unramified map of degree~$j^2$, since its kernel is~$(\frac1j\Lambda)/\Lambda$ and its derivative is~$j$. Let~$h\colon P\to\PP$ be the quotient by~$z\mapsto-z$. Its four ramification points are~$P[2]$, so the quotient has genus zero by Riemann--Hurwitz.

Choose coprime integers~$a,b_0\ge2$ with~$a^2,b_0^2\ge s$. Take distinct~$u_1,\ldots,u_s\in P[a]$ and distinct~$v_1,\ldots,v_s\in P[b_0]$. Write~$W=P_t\times P_z$ for two copies of~$P$ with coordinates~$t,z$, and take~$B=P_t$. Let~$D_{\rm br}$ be the reduced divisor on~$W$ consisting of the~$2s$ sections
\begin{equation*}
 z=u_i,\qquad z=[2]t+v_i\qquad (1\le i\le s)\,.
\end{equation*}
Within either group the sections are disjoint. Each mixed pair meets transversely over the four solutions of~$[2]t=u_i-v_j$. These differences are distinct, since~$P[a]\cap P[b_0]=\{0\}$. Thus there are~$4s^2$ crossings over distinct base points.

\emph{The double cover.}
For each~$i$ choose~$c_i\in P$ with~$[2]c_i=u_i+v_i$ and set~$d_i=c_i-u_i$. Define maps~$U_i,V_i\colon W\to P$ by
\begin{equation*}
 U_i(t,z)=z-t-c_i,\qquad V_i(t,z)=t+d_i\,.
\end{equation*}
The equation~$h(U_i)=h(V_i)$ cuts out the two sections with index~$i$. Indeed~$U_i=-V_i$ gives~$z=u_i$ and~$U_i=V_i$ gives~$z=[2]t+v_i$. Both occur with multiplicity one since~$h$ is unramified at their generic values and the equations are linear in the local coordinate on the second factor. The diagonal has bidegree~$(1,1)$ and~$h^*\OO_{\PP}(1)\simeq\OO_P(2[0])$ by the fibre over~$h(0)$. Pulling back the diagonal under each~$(h\circ U_i,h\circ V_i)$ gives
\begin{equation*}
 \OO_W(D_{\rm br})\simeq\mathcal M^{\otimes2},\qquad
 \mathcal M=\bigotimes_{i=1}^s\bigl(U_i^*\OO_P([0])\otimes V_i^*\OO_P([0])\bigr)\,.
\end{equation*}

Let~$\xi$ be a section of~$\mathcal M^{\otimes2}$ cutting out~$D_{\rm br}$. In the total space of~$\mathcal M$ the equation~$w^2=\xi$ in the tautological coordinate~$w$ defines a cover~$\rho\colon\mathcal X\to W$. The equation is monic, so~$\rho$ is finite flat of degree two. The composite~$f=\operatorname{pr}_1\circ\rho$ is projective and flat. The branch divisor meets the geometric generic fibre of~$W\to B$ in~$2s$ simple points. Thus~$\xi$ cannot be a square in a rational trivialization there. Hence the generic fibre of~$f$ is smooth and geometrically connected, of genus~$1+s=g$ by Riemann--Hurwitz. Flatness then implies that~$\mathcal X$ is integral. The surface is smooth except at the crossings, where it has the normal local equation~$w^2=uv$ in branch coordinates~$u,v$, as in the case~$q=2$ above.

Take~$\mathcal D=0$ and~$L$ the relative canonical divisor for~$\mathcal X\to P_t$. Then~$\OO_{\mathcal X}(L)\simeq\rho^*\mathcal M$. Indeed a nonvanishing relative differential on~$W$ pulls back with a simple zero along the ramification at a general point of each branch section, by the local equation of the cover. There are no other divisorial zeros or poles, and~$w$ cuts out the same divisor as a section of~$\rho^*\mathcal M$. The isolated singularities do not affect this Weil divisor computation.

\emph{The upper bound for every horizontal map.}
The singular values~$S$ are precisely the images of the crossings. In local additive coordinates centred at one crossing, absorb a unit into~$w$ by a local square root. The equation becomes
\begin{equation*}
 w^2=z(z-2t),\qquad (z-t-w)(z-t+w)=t^2\,.
\end{equation*}
Thus the fibre has a node of exponent two in Proposition~\ref{prop:nodal}. After base change of local degree~$e$ over this value, the total space has a singularity of type~$A_{2e-1}$ above the node. Elsewhere the map to the base is smooth, including at the simple branch points. Each normalized component of the nodal fibre maps finitely onto~$P_z$, so it has genus at least one by Riemann--Hurwitz. If the normalization splits, each component has degree one over~$P_z$ and both pass through the unique point above the crossing in the nodal fibre. The smooth fibres are connected by simple branching. Thus all fibres are connected and have no rational components. The base is elliptic and~$|S|=4s^2$. Proposition~\ref{prop:nodal} gives
\begin{equation*}
 h_L(\nu)-\Delta(\nu)\le \frac{|\tau^{-1}S|}{b}\le 4s^2
\end{equation*}
for every horizontal~$\nu$, including those ramified over~$S$.

\emph{Quadratic points attaining the bound.}
Since~$\gcd(a,b_0)=1$, the Chinese remainder theorem gives arbitrarily large positive integers~$l$ satisfying~$l\equiv1\pmod a$ and~$l\equiv0\pmod{b_0}$. Put~$j=2l>2$. The graph~$z=[j]t$ passes through every crossing, since there
\begin{equation*}
 [j]t=[l](u_i-v_k)=u_i\qquad (1\le i,k\le s)\,.
\end{equation*}
Its contacts with each section are simple, by the nonzero derivatives of~$[j]$ and~$[j-2]$. Its total intersection with~$D_{\rm br}$ is~$H_j=s(j^2+(j-2)^2)$. Exactly~$4s^2$ points have multiplicity two and the remaining~$H_j-8s^2$ have multiplicity one.

For large~$j$ the latter number is positive. A simple zero precludes a square in~$\CC(P_t)$, so the inverse image of the graph is generically a quadratic field extension. Since the graph defines a~$\CC(P_t)$-rational point of the second elliptic curve, this extension is the residue field of a degree-two point of~$X$. Let~$C_j$ be the normalization of this inverse image and~$\nu_j\colon C_j\to\mathcal X$ the natural map. Locally a square root of a function of order~$e$ branches precisely for odd~$e$, by removing a square and taking a local square root of the unit. Thus~$C_j\to P_t$ has degree two and~$H_j-8s^2$ simple ramification points. Since~$\mathcal M^{\otimes2}\simeq\OO_W(D_{\rm br})$, the line bundle~$\mathcal M$ has degree~$H_j/2$ on the graph. Pullback to~$C_j$ doubles this degree. Riemann--Hurwitz over the elliptic base and division by two give
\begin{equation*}
 h_L(\nu_j)=\frac{H_j}{2},\qquad
 \Delta(\nu_j)=\frac{H_j-8s^2}{2},\qquad
 h_L(\nu_j)-\Delta(\nu_j)=4s^2\,.
\end{equation*}
For instance, take~$g=2$,~$u_1=v_1=0$,~$a=3$ and~$b_0=2$. Then~$l=4$ is allowed. At~$j=8$ one has~$H_j=64+36=100$ and the two normalized degrees are~$50$ and~$46$. In every genus the surface and~$L$ are fixed as~$j$ grows. Since~$H_j$ tends to infinity, these points realize the maximum in~\eqref{eq:maximum} at unbounded heights.
\end{proof}

\clearpage
\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\pdfbookmark[1]{References}{refs}

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}